\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{
 pdftitle={Monochromatic cliques in random geometric colourings},
 pdfauthor={Mack Grenfell},
 pdfsubject={Diagonal Ramsey constructions and vertex deletion. AI-generated mathematics and text, prepared with OpenAI Codex. Earlier AI reviews by Claude Fable and Gemini Neon XHigh. No human review. Lean checks five auxiliary statements only. No priority claim.},
 pdfkeywords={Ramsey theory, random geometric graphs, Gram matrices, vertex deletion, relative entropy},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
 {-3ex plus -1ex minus -.2ex}{1.35ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
 {-2.5ex plus -.8ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\calD}{\mathcal D}
\newcommand{\calG}{\mathcal G}

\newcommand{\Ber}{D_{\mathrm{Ber}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\para}[1]{\par\smallskip\noindent{\color{coal}\bfseries #1.}\enspace}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Monochromatic cliques in\\random geometric colourings\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 20 December 2026}\par}
\endgroup\vspace{10pt}

\noindent\begingroup\small\textbf{Abstract.}
Assign independent Gaussian or spherical vectors in dimension $d$
to the vertices of a complete graph. Colour every edge by the same
measurable rule on the inner product of its endpoints. If $d/k\to\infty$
and $n\ge2^{(1/2+\eta)k}$ for fixed $\eta>0$, one colour chosen in
advance contains a $K_k$ with high probability even after deletion of
any fixed fraction below $2\eta/(1+2\eta)$ of the vertices. We give
an exponential tail for the largest set avoiding such a clique.
The result extends to randomized rules on matrices of inner products.
For one vector per vertex with $d/k^2\to\infty$,
$(1+\eps)(k/e)2^{(k-1)/2}$ vertices suffice for a monochromatic
$K_k$ with high probability for each fixed $\eps>0$. The proof controls a Gaussian change of
measure on every subset of a proposed clique.\par\endgroup

\section{The model and the deletion bound}\label{sec:model}
Let $k\to\infty$. Fix a finite nonempty index set of blocks.
At each vertex $u\in[n]$ and in each block $j$, draw $r_j$ vectors
$X_{uja}$, $1\le a\le r_j$, in $\R^{d_j}$. All draws are independent. Each block uses either standard
Gaussians or uniform points on the unit sphere. For $u\ne v$ form
\[
 Y_j(u,v)_{ab}=c_j\ip{X_{uja}}{X_{vjb}},\qquad
 c_j=d_j^{-1/2}\ \text{(Gaussian)}\quad\text{or}\quad
 c_j=d_j^{1/2}\ \text{(spherical)}.
\]
Given the labels, colour edges independently, red with probability
$w((Y_j(u,v))_j)$ and blue otherwise. The same measurable
$w:\prod_j\R^{r_j\times r_j}\to[0,1]$ is used on all edges and satisfies
$w((Y_j^\top)_j)=w((Y_j)_j)$. The rule, block count, positive integer
sizes and block types may all vary with $k$ and $n$. Put
\[
 S=k\sum_j r_j^3/d_j,\qquad
 \Ber(q\|p)=q\log(q/p)+(1-q)\log((1-q)/(1-p)),
\]
using natural logarithms, $[n]=\{1,\ldots,n\}$ and continuity at $q=1$.

\begin{theorem}[Vertex deletion]\label{thm:main}
Fix $\eta>0$, let $n\ge 2^{(1/2+\eta)k}$ and suppose $S=o(1)$.
There is a colour $\chi$ chosen before sampling such that the largest
number $F_n$ of vertices inducing no $K_k$ of colour $\chi$ satisfies,
for $p=(1+2\eta)^{-1}$ and every fixed $p<q\le1$,
\[
 \E F_n\le (p+o(1))n,\qquad
 \PP(F_n\ge qn)\le \exp\{-n(\Ber(q\|p)-o(1))\}.
\]
In particular, the probability of no monochromatic $K_k$ is at most
$\exp\{-n(\log(1+2\eta)-o(1))\}$.
\end{theorem}

\noindent
Thus, with probability tending to one, every deletion of at most
$\delta n$ vertices leaves a clique in the same colour, for any fixed
$\delta<1-p$. The choice of vertices may depend on the entire sample.

For example, take two independent spherical vectors per vertex in one
block. A rule may test the sign of the determinant of the $2\times2$
matrix $Y_1(u,v)$, or apply an oscillating function to that determinant.
Here $S=8k/d_1$. No bound on the frequency is required.

\newpage
\section{The diagonal benchmark}\label{sec:benchmark}
Write $R(k,k)$ for the least $n$ such that every red--blue colouring of
$K_n$ contains a monochromatic $K_k$. In the independent fair colouring
the expected number of such cliques is $2\binom nk 2^{-N}$, where
$N=\binom k2$. Put
\[
             n_*=\frac{k}{e}\,2^{(k-1)/2}.
\]
At $n\sim n_*$ the expectation is
$(1+o(1))\,2(n/n_*)^k/\sqrt{2\pi k}$ by Stirling's formula.
In particular it tends to zero at $\lfloor n_*\rfloor$, giving the
classical probabilistic bound of Erd\H{o}s~\cite{Erdos} to leading order.
An exponential improvement by the same first-moment argument would
require reducing the monochromatic probability by $\exp(-\Omega(k^2))$
relative to the fair colouring.

The distinction between equal and unequal clique orders matters here.
For work on unequal orders see \cite{HMS,LN,MSX}, and for the
zero-gap comparison see \cite[proof of Theorem~1.5]{B}.
Our argument uses the same order for the two colours when balancing
their probabilities.

For spherical threshold graphs, Devroye et al.~\cite{DGLU} studied
clique numbers in high dimension. Deka, Luo and Wu~\cite{DLW}
study rare events including complete graphs in geometric threshold
models. Here we allow a common measurable rule on cross-products,
without a monotonicity assumption. We ask how many vertices can
remain after an adversary has destroyed every clique in a colour
fixed before sampling.

We assume $n\ge k$ when discussing a specified $k$-set.

\begin{theorem}[Clique probabilities and sample sizes]\label{thm:sample}
There are absolute constants $C<\infty$ and $s_0>0$ with the following
property. If $S\le s_0$, some deterministic choice of colour $\chi$
satisfies, for all sufficiently large $k$,
\begin{equation}\label{eq:sample}
 \PP([k]\text{ spans a }\chi\text{-clique})\ge
 2^{-N}\exp\{-C(k+k^2S)\}.
\end{equation}
With probability tending to one there is a $\chi$-coloured $K_k$ if
\[
              n\ge k\,2^{k/2}\exp\{C(1+kS)\}.
\]
If $kS=o(1)$, the probability in \eqref{eq:sample} is at least
$2^{-N}\exp\{-o(k)\}$ for a suitable colour, and for each fixed
$\eps>0$ the same colour occurs on a $K_k$ with probability tending
to one when $n\ge(1+\eps)n_*$.
\end{theorem}

The estimates hold along every sequence of admissible rules.
For $S=o(1)$, \eqref{eq:sample} precludes the exponential first-moment
saving. Even a large expected count leaves open how often a sample
contains a clique. The second assertion guarantees a clique with high
probability on a constant multiple of $k2^{k/2}$ vertices when
$kS=O(1)$. Smaller samples may suffice, as a constant rule gives a
clique at $n=k$. The two theorems may select different colours.

\para{Scope}
A rule sees only cross inner products. It has no access to the lengths
of Gaussian labels separately, to inner products within a vertex, or
to an ordering of the endpoints. Thus a general Gaussian distance test
falls outside the model. Even for a single inner product the deletion
theorem requires $d/k\to\infty$. The results allow exceptional choices
of the labels and coins. They give no upper bound on $R(k,k)$.

\para{Proof outline}
We change the law of a single edge, then put independent copies of that
law on a proposed clique. The Gram determinant corrects the cost of this
independence. Its contribution from the conditional mean can have either
sign and can be of order $k^2$. We choose the Gaussian shift and the
colour together to control this term. The cost must also be controlled
on every possible intersection of two cliques. This requires a signed
estimate for triangles, uniform over subsets. Finally we count larger
cliques through each vertex. A set avoiding smaller cliques can keep
only a limited number of vertices from each larger one.

\section{A change of measure on edges}\label{sec:setup}
Write $\norm{\cdot}_F$ for the Frobenius norm and use its Euclidean
sum on tuples, so $\norm{V}_F^2=\sum_j\norm{V_j}_F^2$. Write
$\norm{\cdot}$ for the operator norm and $\norm{\cdot}_*$ for the
sum of singular values. Set
\[
 a_j=\sqrt{d_j}/k,\qquad g(x)=\log(1+x)-x+x^2/2\quad(x>-1).
\]
Functions of symmetric matrices are understood spectrally.

Let $R_V$ be the law of an edge tuple $Y$ with all entries independent
normal of variance one and mean tuple $V$, together with the colour
drawn by $w$. We take each $V_j$ symmetric. A rule given only on
feasible inputs can be extended by $1/2$ elsewhere. For a colour $\chi$
of positive probability $p_\chi$ under $R_V$, write
\[
 Q_e=R_V(\,\cdot\mid\chi),\qquad Z=\E_{Q_e}Y,\qquad
 D_0=-\log p_\chi+\ip{V}{Z}_F-\tfrac12\norm V_F^2 .
\]
Simultaneous transposition gives $Z_j=Z_j^\top$. For probability laws
$U\ll W$, let $D(U\|W)=\int\log(dU/dW)\,dU$. Gaussian density ratios,
with the common colour kernel cancelling, give
\begin{equation}\label{eq:KL}
 D_0=D(Q_e\|R_0),\qquad
 D_0-\tfrac12\norm Z_F^2=D(Q_e\|R_Z)\ge0 .
\end{equation}
Here the colour is part of the observation, even for a randomized rule.
The last inequality follows from convexity of $t\log t$.

For $0<s\le1$ with $I+sZ_j/a_j\succ0$ in every block, define
\begin{equation}\label{eq:F}
 f(s)=sD_0-\sum_j\frac{a_j^2}{s}\tr g(sZ_j/a_j).
\end{equation}
The principal cost on $\ell=sk$ vertices will be $k\ell f(s)/2$.
The term involving $g$ comes from a rank at most $r_j$ contribution
in block $j$. Section~\ref{sec:uniform} will derive the approximation.

\begin{lemma}[Choice of colour and shift]\label{lem:choice}
There are absolute constants $C_1$ and $\gamma>0$ such that one can
choose $V,\chi$ with
\begin{equation}\label{eq:bounds}
 p_\chi\ge1/4,\qquad \norm V_F+\norm Z_F\le C_1,\qquad
 I+Z_j/a_j\succeq I/4\quad\text{for every }j
\end{equation}
and
\begin{equation}\label{eq:slope}
             f(s)\le\log 2-\gamma(1-s)\qquad(0<s\le1).
\end{equation}
When $\lambda=\max_j a_j^{-1}$ tends to zero the choice can also
satisfy $\norm V_F=O(\lambda)$.
\end{lemma}

\noindent
The notation $A\succeq B$ means that $A-B$ is positive semidefinite.
We first prove the endpoint bound $f(1)\le\log 2$. The shift will
cancel a derivative of the average cost when the colours are close
to balance. Away from balance we can spend the surplus probability
of the dominant colour to control its cost alone.

\subsection{A continuous prescription}
If one colour has zero $R_0$-probability, take $V=0$ and the other
colour. Then $Z=0$, $f=0$ and the lemma is immediate. Otherwise the
two probabilities $p=R_V(\mathrm{red})$ and $q=1-p$ are positive for
all $V$. They and the conditional means $Z^\chi$ are continuous in
$V$ by local dominated convergence against Gaussian densities.

Let $W$ take the values $W_R=\sqrt{q/p}$ and $W_B=-\sqrt{p/q}$ with
probabilities $p,q$. Thus $\E W=0$, $\E W^2=1$ and
$H=\E W^3=(q-p)/\sqrt{pq}$. There is a symmetric tuple $U$ with
\[
              Z^\chi=V+W_\chi U,\qquad \norm U_F^2\le 2/\pi .
\]
Indeed the representation follows by averaging. If $U\ne0$, project
$Y-V$ on $U/\norm U_F$ to get a standard normal $X$. For the standard
normal density $\phi$ and distribution function $\Phi$, take
$\Phi(u)=q$. Since $(X-u)(\ind_{\rm red}-\ind_{\{X>u\}})\le0$,
\[
 \sqrt{pq}\,\norm U_F=\E[X\ind_{\rm red}]\le\phi(u).
\]
The product $\Phi(u)\Phi(-u)/\phi(u)^2$ equals
$\int_0^\infty\int_0^\infty
 e^{-(v^2+w^2)/2+u(v-w)}\,dv\,dw$ by translation. Averaging the
integrand with its transpose bounds the integral below by $\pi/2$.

For each eigenvalue $x$ of $U_j/a_j$ we prescribe a new shift
eigenvalue $a_j t(x)$ in the same eigenspace. The prescription depends
on $p$. When $1/4\le p\le3/4$, use the nonnegative root
\begin{equation}\label{eq:root}
                    t(1+t+Hx)=x^2.
\end{equation}
At $x=0$ take $t=0$. The reason for this choice is the identity
\begin{equation}\label{eq:harm}
                  \E(1+t+xW)^{-1}=1 .
\end{equation}
Indeed $W_R+W_B=H$ and $W_RW_B=-1$, so the product of the two
denominators is $1+t+Hx$, positive by \eqref{eq:root} for $x\ne0$.
Their weighted mean is $1+t>0$. Both are positive and the numerator
after taking the weighted reciprocal sum is also $1+t+Hx$. In
particular each denominator is at least its probability.

Outside this interval put $b=\min(p,q)$ and let $D$ denote the more
probable colour. Let $t_0$ be the root \eqref{eq:root} computed with
$p$ replaced by the nearer endpoint, keeping $x$ fixed. Put
$t_1=\max(0,-xW_D)$ with the actual probabilities. Use
\[
 t=(1-\theta)t_1+\theta t_0,\qquad
 \theta=\max\{0,100(b-6/25)\}.
\]
This agrees continuously at both joins. Throughout, $0\le t\le C|x|$
with an absolute $C$, since the root satisfies $t^2\le x^2+|Hx|t$
with bounded $H$ where it is used.

The resulting map $V\mapsto(a_jt(U_j/a_j))_j$ is continuous, including
at repeated eigenvalues. For instance on a compact neighbourhood one
can approximate the continuous scalar function of $p,x$ uniformly by
polynomials. Its image has Frobenius norm at most $C\sqrt{2/\pi}$.
Brouwer's fixed point theorem~\cite{Brouwer} on the closed ball of
this radius gives a fixed point. The space is finite dimensional at
each $k$. There $V_j$ commutes with $U_j$ and the eigenvalues of
$Z_j^\chi/a_j$ are $t+xW_\chi$.

\subsection{The cost at the fixed point}
Put $\psi(y)=y-\log(1+y)$. In sums below each eigenvalue $x$ carries
the weight $a_j^2$ of its block, with multiplicity. For a colour with
positive denominators, expanding \eqref{eq:F} gives
\begin{equation}\label{eq:cost}
 -f_\chi(1)=\log p_\chi+
 \sum_{j,x}a_j^2\{\tfrac12 x^2 W_\chi^2-\psi(t+xW_\chi)\}.
\end{equation}
Here $f_\chi$ uses that colour's own mean and entropy.

\para{Balanced probabilities}
For $1/4\le p\le3/4$, average \eqref{eq:cost} with weights $p,q$.
The expression in braces averages to
$h(x)=\E\log(1+t+xW)-t+x^2/2$. Holding $p$ fixed,
\eqref{eq:harm} cancels the derivative of $t$. For $x\ne0$ it also
gives $\E[W/(1+t+xW)]=-t/x$, so $h'(x)=x-t/x$.
Completing a square in \eqref{eq:root} gives
\[
        t=(1+H^2/4)x^2-(t+Hx/2)^2\le (1+H^2/4)x^2.
\]
Thus $h'(x)\ge-H^2x/4$ for $x>0$, with the inequality reversed
for $x<0$. Integrating from zero gives $h(x)\ge-H^2x^2/8$ on both
sides. Since $\sum_{j,x}a_j^2 x^2=\norm U_F^2\le2/\pi$, the average of
$\log 2-f_\chi(1)$ is at least
\[
 p\log(2p)+q\log(2q)-H^2/(4\pi)
 \ \ge\ H^2\bigl(pq/2-1/(4\pi)\bigr)\ \ge\ 0.
\]
Indeed the entropy expression has second derivative $1/(pq)\ge4$
and minimum zero at $1/2$, and $pq\ge3/16$. Choose a colour attaining
at least the average.

\para{Dominant colour}
For $b\le6/25$ take $D$. Then $t+xW_D=\max(0,xW_D)$, so
$\psi(t+xW_D)\le x^2W_D^2/2$ by integration. Thus
$f_D(1)\le-\log(19/25)$.

\para{The transition}
For $6/25\le b\le1/4$ choose $D$. Put $y=|x|/\sqrt3$ and
$y'=|xW_D|\le y$. We need
\begin{equation}\label{eq:trans}
         1+t+xW_D\ge3/4,\qquad \psi(t+xW_D)\le9y^2/4 .
\end{equation}
These hold at $t_1$, so by convexity it suffices to check $t_0$.

If $xW_D\ge0$, then $t_0(1+t_0-2y)=3y^2$. Set $u=t_0+y$, so
$y=u(1+u)/(1+4u)$. Monotonicity on $[0,\infty)$ reduces the claim
to $\psi(u)\le9y^2/4$. The derivative of $9y^2/4-\psi(u)$ is
$uP(u)/((1+u)(1+4u)^3)$, where
\[
 P(u)=\tfrac92(1+u)^2(1+2u+4u^2)-(1+4u)^3.
\]
For $v\ge0$ the identities
\begin{align*}
 P(1+v)&=1+6v+\tfrac{87}2v^2+53v^3+18v^4,\\
 (1+v)^4P(1/(1+v))&=1-2v+\tfrac{63}2v^2+20v^3+\tfrac72v^4
\end{align*}
give positivity on both ranges. The difference vanishes at zero.

If $xW_D<0$, then $t_0(1+t_0+2y)=3y^2$, whence $0\le t_0<y$.
Now $u=y-t_0$ satisfies $y(1-4u)=u(1-u)$. By continuity from zero
$u<1/4$, since equality is impossible. Thus $t_0-y'\in[-u,t_0]$.
At the endpoints $\psi(-u)\le u^2/(2(1-u))$ and
$\psi(t_0)\le t_0^2/2$, both at most $2y^2/3$. This proves
\eqref{eq:trans}. As $W_D^2\ge6/19$ and $9y^2/4=3x^2/4$, we obtain
\[
 \log2-f_D(1)\ge
 \log(3/2)-\left(\tfrac34-\tfrac3{19}\right)\tfrac2\pi>0,
\]
using $\pi>3$ and $\log(3/2)>2/5$ (integrate $1/x$ by the midpoint
lower bound). This completes the endpoint proof. All selected colours
satisfy \eqref{eq:bounds}, since $|W_\chi|\le\sqrt3$.

\subsection{Smaller intersections and small shifts}
For $x>-1$,
\[
 xg'(x)-g(x)=x^2/2+x/(1+x)-\log(1+x)\le x^2/2,
\]
since the last two terms have maximum zero at zero. Differentiating
\eqref{eq:F} and applying \eqref{eq:KL} gives
\[
 f'(s)\ge D_0-\tfrac12\norm Z_F^2
          =D(Q_e\|R_Z)\ge-\log R_Z(\chi)\ge0 .
\]
The penultimate inequality follows by conditioning $R_Z$ on $\chi$.
If $p_\chi\ge19/25$, the endpoint already has fixed slack. Otherwise
Cauchy--Schwarz and $\E_{R_Z}(dR_V/dR_Z)^2=e^{\norm{V-Z}_F^2}$ give
\[
 R_Z(\chi^c)\ge R_V(\chi^c)^2e^{-\norm{V-Z}_F^2}
 \ge (6/25)^2 e^{-C_1^2}.
\]
This gives an absolute positive lower bound on $f'$ in the latter case.
Together these estimates prove \eqref{eq:slope}.

For $\lambda\to0$, if a colour has $R_0$-probability at least $3/5$,
take that colour with $V=0$. Its mean has bounded norm by the projection
bound, so $\sum_j a_j^2|\tr g(Z_j/a_j)|=O(\lambda)$ by the cubic
bound near zero. The endpoint has fixed slack and \eqref{eq:bounds}
holds for large $k$. Otherwise both probabilities stay in $[1/4,3/4]$
on a fixed small ball around zero, since the change in either is at
most $(e^{\norm V_F^2}-1)^{1/2}$ by Cauchy--Schwarz. In this ball
$|x|\le C\lambda$ and \eqref{eq:root} gives $t=O(x^2)$ uniformly.
The image norm is then $O(\lambda)\norm U_F$, so the map preserves
the ball and its fixed point has the required size. This proves
Lemma~\ref{lem:choice}.\hfill$\square$

\section{The two laws on a clique}\label{sec:laws}
Fix the choice of Lemma~\ref{lem:choice} at order $k$. We use that
same choice at every restriction to $\ell\le k$ vertices. Assume
$S\le s_0\le1/2$, so $\ell r_j\le d_j/2$ for all $j$.
For one block write $r=r_j$, $d=d_j$ and $m=\ell r$. Let $M$ be the
ordinary Gram matrix of the $m$ vectors in vertex order. We observe
the full matrix
\[
 G=(M-dI)/\sqrt d\quad\text{or}\quad G=\sqrt d\,(M-I)
\]
in the Gaussian or spherical case, respectively. The $(u,v)$
submatrix for $u\ne v$ is $Y_j(u,v)$. Write $\calD_\ell$ for the
domain where $I+G_j/\sqrt{d_j}$ is positive definite for every $j$,
with spherical diagonals fixed at zero in $G_j$.

Let $P_\ell$ be the actual law of the full matrices and colours.
Under the independent reference law $P_\ell^0$, each $G_j$ is
symmetric with independent standard normals above the diagonal and
independent $N(0,2)$ entries on the diagonal, replaced by zeros for
a spherical block. Blocks are independent and colours use the same
kernel as before. Under $Q_\ell$ replace the observations on distinct
edges, independently, by $Q_e$. Leave the within-vertex entries
independent with their reference laws. These three families are each
consistent under restriction. Independence between blocks on the same
edge need not survive under $Q_\ell$.

\begin{lemma}[Gram density]\label{lem:density}
On $\calD_\ell$ the log density of $P_\ell$ relative to $P_\ell^0$
is the sum over blocks of
\begin{equation}\label{eq:gram}
 A_{m,d}+\frac{d-m-1}{2}\log\det(I+G/\sqrt d)
        -\frac{\sqrt d}{2}\tr G+\frac14\tr G^2,
 \qquad |A_{m,d}|\le C m^3/d .
\end{equation}
The value of $A_{m,d}$ may depend on block type. The bound is absolute. Outside this domain the
density is zero, up to null sets.
\end{lemma}

\begin{proof}
For Gaussian vectors write $M=LL^\top$ using successive orthogonal
projections, with $L$ lower triangular and positive on the diagonal.
Conditional on previous vectors the new coordinates along their
orthonormal basis are independent standard normals, independent of the
perpendicular length $L_{ii}\sim\chi_{d-i+1}$. These conditional laws
are constant, so all lower triangular entries are independent.
The density of $\chi_\nu$ at $x>0$ is
$2^{1-\nu/2}x^{\nu-1}e^{-x^2/2}/\Gamma(\nu/2)$ by polar coordinates.
The Jacobian of $L\mapsto M$ is $2^m\prod_i L_{ii}^{m+1-i}$, since
row $i$ contributes $\prod_{h<i}L_{hh}$ for its first $i-1$ entries
and $2L_{ii}$ for the last. Division gives the density on the
independent entries of $M>0$,
\[
 \frac{(\det M)^{(d-m-1)/2} e^{-\tr M/2}}
 {2^{dm/2}\Gamma_m(d/2)},\qquad
 \Gamma_m(d/2)=\pi^{m(m-1)/4}\prod_{i=0}^{m-1}\Gamma((d-i)/2).
\]
The correlation matrix $R$ of these vectors is the spherical Gram
matrix. Writing $M_{ab}=\sqrt{M_{aa}M_{bb}}R_{ab}$ gives Jacobian
$\prod_i M_{ii}^{(m-1)/2}$ on the off-diagonal entries. The powers
of $M_{ii}$ become $d/2-1$. Integrating gives density
$\Gamma(d/2)^m(\det R)^{(d-m-1)/2}/\Gamma_m(d/2)$ on $R>0$ with
unit diagonal.

Changing to $G$ and dividing by the reference density, proportional
to $\exp(-\tr G^2/4)$, gives the variable terms of \eqref{eq:gram}.
For the sphere, putting $h=\binom m2$, the log constant is
\[
 m\log\Gamma(d/2)-\log\Gamma_m(d/2)+\tfrac h2\log(2\pi/d).
\]
Stirling's formula with remainder $O(1/x)$ for $\log\Gamma(x)$ gives,
by expanding $\log(1-i/d)$ for $i\le d/2$,
\[
 \log\Gamma(d/2)-\log\Gamma((d-i)/2)
   =\tfrac i2\log(d/2)+O((1+i^2)/d).
\]
The main terms cancel since $\sum_{i<m}i=h$ with indices starting at
zero. In the Gaussian case evaluate at $G=0$. Conditional on zero
diagonal fluctuations the off-diagonal scaling is exactly the spherical
one, by independence of lengths and directions. The extra log constant
is $m$ times the log density ratio at zero of $(\chi_d^2-d)/\sqrt d$
to $N(0,2)$. This ratio is
$\sqrt{4\pi d}\,d^{d/2-1}e^{-d/2}/(2^{d/2}\Gamma(d/2))=1+O(1/d)$
by Stirling. This proves the uniform bound. The edge kernels cancel
in both cases.
\end{proof}

We use the likelihood $L_\ell=d(Q_\ell|_{\calD_\ell})/dP_\ell$,
where the restriction is \emph{unnormalized}. It is zero off the
domain or if any edge has the wrong colour. We take $\log 0=-\infty$,
so infeasible data have infinite absolute log-likelihood error. Otherwise use the fixed
version
\begin{equation}\label{eq:L}
 \log L_\ell=\binom\ell2 D_0+
 \sum_{u<v}\ip{V}{Y(u,v)-Z}_F
 -\log(dP_\ell/dP_\ell^0).
\end{equation}
Indeed each edge contributes the Gaussian shift and the factor
$1/p_\chi$ on its colour event. The density in Lemma~\ref{lem:density}
is positive inside the domain. This construction makes no assumption
of global absolute continuity of $Q_\ell$ with respect to $P_\ell$.

\section{Simultaneous likelihood bounds}\label{sec:uniform}
For $A\subseteq[k]$ write $G_j[A]$ for compression to the vectors at
vertices of $A$. Write $L_\ell(A)$ for \eqref{eq:L} on the induced data.
Set
\[
 \ell=|A|,\quad b=k-\ell,\quad
 \tau=\min(1,\lambda)+\norm V_F,\quad
 M_\ell=\frac{k\ell}{2} f(\ell/k)-\frac{\ell}{2}D_0 .
\]
Thus $M_\ell=\binom\ell2 D_0-\frac12\sum_j d_j\tr g(\ell Z_j/\sqrt{d_j})$.
We retain the linear correction in $\ell$ because it affects the
constant in the sample size.

\begin{proposition}\label{prop:uniform}
For each $0<\rho<1$ there are $C_\rho<\infty$ and $s_\rho>0$ such
that if $S\le s_\rho$ and $k$ is sufficiently large, with $Q_k$-probability
at least $1-\rho$ the sample belongs to $\calD_k$ and simultaneously
for every nonempty $A\subseteq[k]$,
\begin{equation}\label{eq:master}
 \left|\log L_\ell(A)-M_\ell\right|
 \le C_\rho\left[\ell(kS+\sqrt{kS})+k\sqrt{\ell S}+
 \tau\begin{cases}
 \ell\sqrt k,&\ell<k/2,\\
 k(1+\sqrt b),&\ell\ge k/2 .
 \end{cases}\right]
\end{equation}
If $S=o(1)$, the maximum over $A$ of the error divided by $k\ell$ tends
to zero in $Q_k$-probability. In that case also
\begin{equation}\label{eq:singleton}
           \max_{v\in[k]}|\log L_1(\{v\})|=o_{\PP}(1)
           \quad\text{under }Q_k .
\end{equation}
\end{proposition}

\noindent
All probabilities and moments in this section use $Q_k$.
Bounds denoted $O_\rho$ hold simultaneously over the indicated sets.
For each of the finitely many estimates below one can make its
exceptional probability as small as desired by increasing the implied
constant or decreasing $s_\rho$. Allocate a total of at most $\rho$
to their union. Absolute constants may change between lines.

\subsection{Centred matrices and spectral bounds}
Let $J_k$ be the matrix of ones. Decompose
\[
 H_j=(J_k-I_k)\otimes Z_j/\sqrt{d_j},\qquad
 B_j=G_j-\sqrt{d_j}H_j,\qquad X_j=B_j/\sqrt{d_j}.
\]
In particular $B_j$ is centred even on the diagonal vertex blocks.
The joint vector of centred entries on one edge is subgaussian in
every direction, with an absolute constant. In detail, before centring
the entries have law bounded by four times $N(V,I)$, since
$p_\chi\ge1/4$. Thus any centred unit projection $U$ satisfies
$\E e^{cU^2}\le C$ for absolute $c,C$, using also \eqref{eq:bounds}.
For $|t|\le1$ Taylor's formula and $\E U=0$ give
$\E e^{tU}\le1+Ct^2$. For $|t|>1$ use $tU\le cU^2+t^2/(4c)$.
Hence $\E e^{tU}\le e^{Ct^2}$ for all $t$.

Independence across edges and the Gaussian within-vertex entries now
give, for deterministic coefficient matrices $C_j$ and $u>0$,
\begin{equation}\label{eq:linear}
 \PP\left(\left|\sum_j\ip{C_j}{B_j}_F\right|>u\right)
 \le 2\exp\left(-\frac{cu^2}{\sum_j\norm{C_j}_F^2}\right).
\end{equation}
Indeed combine transposed coefficients first, increasing squared norm
by at most a factor two, multiply moment bounds and optimize the
exponential Markov inequality. Zero coefficients give zero fluctuation.
This argument requires no independence between blocks on an edge.

For each block
\begin{equation}\label{eq:op}
 \E\norm{B_j}^h\le C_h(kr_j)^{h/2}\quad(h=2,4),\qquad
 \E\sum_j\norm{X_j}^2\le CS .
\end{equation}
To see this, apply \eqref{eq:linear} to $uu^\top$ for unit $u$ on
a $1/4$-net in dimension $kr_j$. A maximal separated set has at most
$9^{kr_j}$ points by packing disjoint balls of radius $1/8$.
Approximating a maximizing unit vector bounds the norm by twice the
maximum absolute quadratic form on the net. Integrating the resulting
tail $\min(1,2\cdot9^{kr_j}e^{-ct^2})$ at norm $2t$ proves the moment
bounds. The same argument on a single vertex uses dimension $r_j$.

The eigenvalues of $H_j$ are $(k-1)z/\sqrt{d_j}$ and $-z/\sqrt{d_j}$
with the latter repeated $k-1$ times, for each eigenvalue $z$ of $Z_j$.
By \eqref{eq:bounds} and $1/\sqrt{d_j}\le\sqrt{S/k}$ we have
$I+H_j\succeq I/4$ for large $k$. By \eqref{eq:op} and Markov's
inequality, taking $s_\rho$ small ensures $\max_j\norm{X_j}\le1/8$
except with arbitrarily small probability. On this event
\begin{equation}\label{eq:domain}
 I+sH_j[A]+tX_j[A]\succeq I/8
 \quad(0\le s,t\le1)
\end{equation}
for all compressions. In particular the full sample is feasible.
If $S=o(1)$ this event has probability tending to one.

\subsection{The determinant and its mean term}
Suppress the block index when unambiguous. Replacing $d-m-1$ by $d$
in \eqref{eq:gram} leaves, apart from the constant,
$\frac d2\tr g(G[A]/\sqrt d)$. The summed constants cost
$O(\ell^3 S/k)$. For the replacement error use
$|\log(1+x)-x|\le Cx^2$ on $x\ge-7/8$. The nonlinear error is bounded by
\[
 C\ell\sum_j r_j\tr(G_j^2)/d_j=O_\rho(\ell kS),
\]
since compression decreases squared Frobenius norm and
$\E\tr G_j^2\le C(kr_j)^2$ by the entry bounds. The remaining signed
linear sum uses only independent Gaussian diagonals or zeros.
At fixed $A$ its variance is at most $C\sum_j(\ell r_j)^3/d_j
=C\ell^3 S/k$. A union bound over $2^k$ subsets gives
$O_\rho(\ell^{3/2}\sqrt S)$, at most $O_\rho(\ell\sqrt{kS})$.

For symmetric $H,X$ satisfying \eqref{eq:domain} we use
\begin{equation}\label{eq:mixed}
 \tr g(H+X)=\tr g(H)+\tr g(X)+\tr(g'(H)X)
             +O(\norm H_*\norm X^2).
\end{equation}
Indeed differentiate $\tr g(H+tX)-\tr g(tX)$ in $t$ using the log
determinant derivative. After removing the derivative at zero the
integrand pairs $X$ with
$g'(H+tX)-g'(tX)-g'(H)+g'(0)$.
Since $g'(u)=u-1+(1+u)^{-1}$, only the inverse remains. For
$R=(I+sH+vX)^{-1}$ the mixed derivative is
$RHRXR+RXRHR$. Its nuclear norm is at most $C\norm H_*\norm X$ by
\eqref{eq:domain}. Integrate over $[0,1]\times[0,t]$ and use
$|\tr(AX)|\le\norm A_*\norm X$ to get \eqref{eq:mixed}.

Apply this to $H_j[A],X_j[A]$. As
$\norm{H_j[A]}_*\le2\ell\sqrt{r_j}\norm{Z_j}_F/\sqrt{d_j}$, the
remainders after multiplying by $d_j$ sum in absolute value to at most
\[
 C\ell\sum_j\frac{\sqrt{r_j}\norm{Z_j}_F\norm{B_j}^2}{\sqrt{d_j}}
       =O_\rho(\ell\sqrt{kS}).
\]
Indeed the expectation after removing $\ell$ is bounded by
$Ck\sum_j r_j^{3/2}\norm{Z_j}_F/\sqrt{d_j}\le C\sqrt{kS}$
by Cauchy--Schwarz. For the deterministic terms,
\begin{equation}\label{eq:mean}
 \sum_j d_j\tr g(H_j[A])=
 \sum_j d_j\tr g(\ell Z_j/\sqrt{d_j})+O(\tau\ell).
\end{equation}
On the comparison intervals $|g'(x)|=x^2/(1+x)\le
C\min(1,\lambda)|x|$, since $x\ge-3/4$ and $|x|\le C_1\lambda$.
Thus changing $\ell-1$ to $\ell$ and discarding the $\ell-1$
copies of $-Z_j/\sqrt{d_j}$ each cost at most
$C\tau\ell\norm{Z_j}_F^2$ per block.

\subsection{The linear fluctuations}
The fluctuation in \eqref{eq:L} and the linear term of \eqref{eq:mixed}
multiplied by $d_j$ are linear forms as in \eqref{eq:linear}. For the
latter the coefficients are $\sqrt{d_j}\,g'(H_j[A])$, padded by zeros.
Since $g'(0)=0$, one may pad before applying $g'$. On the mean spectra
\[
 \norm{g'(U)-g'(W)}_F
   \le C\min(1,\lambda)\norm{U-W}_F .
\]
For the absolute bound use the inverse difference identity with
$g'(U)=U-I+(I+U)^{-1}$. For $\lambda\le1$ use
$g'(U)=U^2(I+U)^{-1}$, expand the product difference and use
$\norm U,\norm W\le C_1\lambda$.

It follows that each form has joint coefficient norm $O(\tau\ell)$.
The difference from its full-set form has norm $O(\tau\sqrt{kb})$,
since deletion changes at most $2kb$ copies of $Z_j$ in
$\sqrt{d_j}H_j$ and the shift term simply uses $V_j$ on retained edges.
For $\ell<k/2$, \eqref{eq:linear} and a union bound over $2^k$ sets
cost $O_\rho(\tau\ell\sqrt k)$. For $\ell\ge k/2$ bound the full-set
forms once at $O_\rho(\tau k)$, then use the union bound on the
differences at $O_\rho(\tau k\sqrt b)$ for $b\ge1$. This avoids
a factor $\sqrt k$ at full overlap.

\subsection{Signed triangles}
The remaining term in \eqref{eq:mixed} is $\tr g(X)$. Taylor expansion
on $\norm X\le1/8$ gives
\[
 \sum_j d_j\tr g(X_j[A])=
 \frac13\sum_j\frac{\tr(B_j[A]^3)}{\sqrt{d_j}}+
 O\left(\ell\sum_j r_j\norm{B_j}^4/d_j\right).
\]
The remainder is $O_\rho(\ell kS)$ by \eqref{eq:op}. The cubic sum
must retain its signs across blocks. Write $B_j=D_j+E_j$ where $D_j$
consists of the within-vertex blocks and $E_j$ has those blocks zero.
By compression $\norm{D_j}\le\norm{B_j}$, so
\[
                    T=\sum_j r_j\norm{E_j}^4/d_j=O_\rho(kS).
\]

For a single vertex $v$ put $D_{jv}=D_j[\{v\}]$. We have
\begin{equation}\label{eq:D3}
 \E\left(\sum_j\frac{\tr(D_{jv}^3)}{\sqrt{d_j}}\right)^2\le CS/k .
\end{equation}
Indeed the summands are independent and centred by sign symmetry.
In a block of size $r$, the terms in $\tr D_{jv}^3$ with distinct
indices group into six copies of each unordered triangle. Distinct
triangles are uncorrelated because an edge occurs just once in the
product. The second moment is $O(r^3)$. Writing $D=D_{jv}$, the terms
with two indices are $3\sum_i D_{ii}\sum_{h\ne i}D_{ih}^2$.
Condition on the off-diagonals. The conditional variance is at most
$18\sum_i(\sum_{h\ne i}D_{ih}^2)^2$, of expectation $O(r^3)$.
The diagonal cubes have total variance $O(r)$. Squaring the sum of
the three groups costs at most a factor three. This proves
\eqref{eq:D3}, including the case of zero diagonals. The maximum
absolute sum over $k$ vertices is $O_\rho(\sqrt S)$ by a union bound,
so pure diagonal terms cost $O_\rho(\ell\sqrt S)$.

Two factors of $D_j$ give trace zero. One factor gives
$3\tr(D_j[A]E_j[A]^2)$ by cyclicity. Conditional on all $E_j$ the
weighted sum is centred Gaussian with variance at most
\[
 C\sum_j d_j^{-1}\norm{E_j[A]^2}_F^2\le C\ell T ,
\]
since the within-vertex entries are independent of the edges and each
symmetric pair is repeated at most twice. On $T\le C_\rho kS$ the
Gaussian tail and a union over $2^k$ choices give a simultaneous
$O_\rho(k\sqrt{\ell S})$ bound.

For three pairwise disjoint sets $U,V,W$ of total size $\ell$,
write $E_j[U,V]$ for the corresponding rectangle. Consider
\[
 Z(U,V,W)=\sum_j d_j^{-1/2}
 \tr\big(E_j[U,V]E_j[V,W]E_j[W,U]\big).
\]
Expose only the edges between $U,V$ and between $V,W$. Conditional
on them the last rectangle uses independent centred edge vectors.
The tail in \eqref{eq:linear} applies with squared coefficient norm
\[
 R=\sum_j d_j^{-1}\norm{E_j[U,V]E_j[V,W]}_F^2\le\ell T ,
\]
by the rank and operator norm bounds for the product. Here $R$ is
measurable with respect to the exposed edges, whereas $T$ need not be.
In particular
\[
 \PP\big(|Z(U,V,W)|>u,\ T\le C_\rho kS\big)
 \le\PP\big(|Z(U,V,W)|>u,\ R\le C_\rho\ell kS\big)
 \le 2e^{-cu^2/(C_\rho\ell kS)} .
\]
Thus $O_\rho(k\sqrt{\ell S})$ holds over all at most $4^k$ triples.
Assign each vertex of $A$ independently to one of three parts with
equal probabilities. Every ordered triple of distinct vertices occurs
in the specified order with probability $1/27$. As $E_j$ has zero
diagonal blocks, $\sum_j\tr(E_j[A]^3)/\sqrt{d_j}$ is exactly $27$
times the assignment average of $Z(U,V,W)$. This proves the required
bound for the last group.

Combining the estimates in \eqref{eq:L} gives \eqref{eq:master}.
When $S=o(1)$ its right side divided by $k\ell$ tends uniformly to
zero for fixed $\rho$, since $\tau=O(1)$. Then let $\rho$ tend to zero.

\subsection{Single vertices}
There are no edges at a single vertex, so both the shift term and
$H_j[\{v\}]$ vanish. We can sharpen the estimate directly, using the
original density \eqref{eq:gram}. For a fixed vertex the summed
constants are $O(S/k)$. The signed linear error in replacing $d-r-1$
by $d$ has variance $O(S/k)$, and the signed cubic has second moment
$O(S/k)$ by \eqref{eq:D3}. On the spectral event \eqref{eq:domain}
with $\max_j\norm{X_j}\le1/8$, the two remaining errors are bounded by
\[
 C\sum_j \frac{r_j}{d_j}
 \left(\tr D_{jv}^2+\norm{D_{jv}}^4\right).
\]
Its expectation is $O(S/k)$ by the single-vertex version of
\eqref{eq:op}. A union bound over the $k$ vertices using Chebyshev's
and Markov's inequalities proves \eqref{eq:singleton} when $S=o(1)$.
This finishes Proposition~\ref{prop:uniform}.\hfill$\square$

\section{Counting cliques with weights}\label{sec:weights}
The full likelihood need not have a useful second moment without a
cutoff. We impose a bound at every intersection size before counting.
Choose positive deterministic thresholds $u_\ell$ for $1\le\ell\le k$.
Let $\calG$ be membership in $\calD_k$ together with
$L_{|A|}(A)\le u_{|A|}$ for every nonempty subset $A$. In the actual
$n$-vertex sample give each $k$-set $T$ weight
\[
 W_T=L_k(T)\ind_{\calG(T)},\qquad
 \mu=\E W_T=Q_k(\calG).
\]
Positive weight requires a $\chi$-clique. Feasibility and all tests on
subsets of an intersection are inherited from either accepted set.

\begin{lemma}\label{lem:overlap}
If $|T\cap T'|=\ell\ge1$, then $\E W_TW_{T'}\le\mu u_\ell$.
For disjoint sets the expectation is $\mu^2$. Consequently for
$\mu>0$,
\begin{equation}\label{eq:second}
 \frac{\Var(\sum_T W_T)}{(\E\sum_T W_T)^2}
 \le\frac1\mu\sum_{\ell=1}^k
        \binom k\ell \frac{(k)_\ell}{(n)_\ell}u_\ell ,
\end{equation}
where $(m)_\ell=m(m-1)\cdots(m-\ell+1)$.
\end{lemma}

\begin{proof}
Condition on the latent vectors at $A=T\cap T'$ and on its internal
edge colours. The two extensions use disjoint remaining vectors and
edge coins, hence are conditionally independent. Each conditional
expectation is a function of the observed full Gram matrices and
colours on $A$. Indeed two families with identical Gram matrices are
related in each block by an isometry of their spans, which extends
to an orthogonal map of the ambient space. The remaining labels are
rotation invariant. A measurable representative can be obtained by
taking the positive square root of the ordinary Gram matrix and
padding its rows with zeros.

For every nonnegative test function $h$ of these shared observations,
restriction of measures gives
\[
 \E[W_T h]=\int_{\calG} h\,dQ_k
 \le\int_{\calD_\ell}\ind_{\{L_\ell\le u_\ell\}}h\,dQ_\ell
 =\int \ind_{\{L_\ell\le u_\ell\}} L_\ell h\,dP_\ell .
\]
Therefore the conditional expectation is at most $u_\ell$. Bound one
factor by this and integrate the other to get the claim, also valid
when $T=T'$. Disjoint sets are independent. For a fixed $T$ and a
uniform $T'$, each specified $\ell$-subset of $T$ lies in $T'$ with
probability $(k)_\ell/(n)_\ell$. Summing over choices bounds the
probability of overlap at least $\ell$. Discarding the subtracted
$\mu^2$ on intersecting pairs proves \eqref{eq:second}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sample}}
Take $\rho=1/2$ in Proposition~\ref{prop:uniform}. By
\eqref{eq:slope} and $D_0\ge0$,
\[
 M_\ell\le \tfrac12 k\ell\log2-\tfrac\gamma2\ell b.
\]
There exist absolute $c>0,C_2<\infty$ such that we can take
\begin{equation}\label{eq:cut}
 \log u_\ell=\tfrac12(k-1)\ell\log 2-c\ell b+C_2\ell(1+kS)
\end{equation}
and have $\mu\ge1/2$, after decreasing $s_0$. Indeed $\tau$ is
bounded. For $\ell<k/2$, the ratio of
$k\sqrt{\ell S}+\ell\sqrt k$ to $\ell b$ is at most
$2\sqrt{S/\ell}+2/\sqrt k$. Choose $s_0$ small and $k$ large to
absorb these errors into $\gamma\ell b/4$ after multiplication by
their constants. For $\ell\ge k/2$, $k\sqrt{\ell S}\le
\sqrt2\,\ell\sqrt{kS}$, and any fixed multiple of $k(1+\sqrt b)$
is at most $\gamma\ell b/4+O(\ell)$ since $k\le2\ell$. All remaining
errors, including the shift from $k$ to $k-1$, fit in $C_2\ell(1+kS)$.

The probability of a specified $\chi$-clique is at least $\mu/u_k$,
since $W_T\le u_k$ and vanishes otherwise. This proves
\eqref{eq:sample} after increasing $C$. In \eqref{eq:second} use
$(k)_\ell/(n)_\ell\le(k/n)^\ell$. At the first sample size in
Theorem~\ref{thm:sample} the bound is at most
\[
 2\sum_{\ell=1}^k\binom k\ell
       \exp\{-(C-C_2)\ell(1+kS)-c\ell(k-\ell)\}.
\]
For $\ell<k/2$ use $\binom k\ell\le k^\ell$, and for $\ell\ge k/2$
use $\binom k\ell\le(2e)^\ell$. Both sums vanish for
$C>C_2+\log(2e)+1$. Chebyshev's inequality gives a positive count
with probability tending to one.

\para{The leading constant}
Now $kS=o(1)$, so $\lambda\le\sqrt{kS}=o(1)$ and
Lemma~\ref{lem:choice} gives $\tau=o(1)$. We claim that \eqref{eq:cut}
can be replaced, for some absolute $c'>0$ and deterministic
$\xi_k\to0$, by
\begin{equation}\label{eq:fine}
       \log u_\ell=\tfrac12(k-1)\ell\log2-c'\ell b+\xi_k\ell .
\end{equation}
For $\ell<k/2$ the last term of \eqref{eq:cut} can be absorbed by
halving $c$. For $\ell\ge k/2$, \eqref{eq:master} costs
$o(\ell)(1+\sqrt b)$ uniformly. The cubic bound on $g$ and
\eqref{eq:bounds} imply
\[
 \left|\sum_j\frac{a_j^2}{s}\tr g(sZ_j/a_j)\right|
 \le C s^2\lambda\sum_j\norm{Z_j}_F^2=O(\lambda).
\]
Consequently $f(s)-D_0\le O(\lambda)$ since $s\le1$ and $D_0\ge0$.
The exact binomial correction now gives
\[
 M_\ell=\tfrac12(k-1)\ell f(s)+\tfrac\ell2(f(s)-D_0)
 \le\tfrac12(k-1)\ell\log2-\tfrac\gamma2(1-1/k)\ell b+O(\lambda\ell).
\]
This proves \eqref{eq:fine} with $\mu\ge1/2$ and hence the refined
probability estimate at $\ell=k$.

For $n\ge(1+\eps)n_*$, the summands in \eqref{eq:second} with
$\ell<k/2$ sum to $o(1)$ as before, since $k2^{(k-1)/2}/n\le e$.
For $\ell\ge k/2$ retain $(k)_\ell=k!/b!$ and use
$(n)_\ell\ge(1-o(1))n^\ell$ uniformly by $k^2/n=o(1)$.
Stirling gives
\[
 \binom k\ell \frac{k!}{b!}(e/k)^\ell
      \le C\sqrt k\, k^{2b}.
\]
Thus the remaining sum is at most
\[
 C\sqrt k\sum_{0\le b\le k/2}
 \exp\{2b\log k-c'\ell b-(\log(1+\eps)-\xi_k)\ell\},
 \qquad \ell=k-b .
\]
The $b=0$ term tends to zero exponentially, and for $b\ge1$ the
negative term of order $kb$ dominates $2b\log k$. This proves
Theorem~\ref{thm:sample}.\hfill$\square$

\section{How much of the sample can survive?}\label{sec:delete}
We return to $S=o(1)$ and a fixed exponential gap above $2^{k/2}$.
For deletion, the cutoffs must retain mass tending to one. Our aim is
to give each vertex approximately the same share of the clique count.
Mean-square convergence suffices because it controls the total absolute
error over \emph{any} set of vertices, even one chosen after sampling.

\begin{lemma}[Weighted degrees]\label{lem:degrees}
For $n\ge2^{(1/2+\eta)k}$ with fixed $\eta>0$, there are weights as in
Section~\ref{sec:weights} with $\mu=1-o(1)$ for which
\[
 D_v=\binom{n-1}{k-1}^{-1}\sum_{T\ni v}W_T
 \quad\text{satisfies}\quad
                  \E(D_v-1)^2=o(1)
\]
uniformly in $v$.
\end{lemma}

\begin{proof}
By \eqref{eq:bounds}, $D_0=O(1)$ and $|g(x)|\le Cx^2$ for
$x\ge-3/4$, so $M_\ell\le C_3\ell^2$. Also
$M_\ell\le(\log2)k\ell/2$. Proposition~\ref{prop:uniform} allows
deterministic $h_k,e_k\downarrow0$ sufficiently slowly that
$\mu=1-o(1)$ with
\[
 u_1=e^{h_k},\qquad
 \log u_\ell=\min\{C_3\ell^2,(\log2)k\ell/2\}+e_k k\ell
                 \quad(2\le\ell\le k).
\]
Indeed each of the two normalized maxima in that proposition tends
to zero in probability, so one may use successive thresholds $1/m$
once the failure probability is below $1/m$.

Two independent uniform $k$-sets through $v$ intersect in at least
$\ell$ vertices with probability at most $(k^2/(n-1))^{\ell-1}$ by
the union bound on their remaining vertices. Lemma~\ref{lem:overlap}
therefore gives
\[
 \E D_v^2\le\mu u_1+
            \mu\sum_{\ell=2}^k(k^2/(n-1))^{\ell-1}u_\ell .
\]
For $2\le\ell\le\alpha k$ take $\alpha>0$ so small that eventually
$2(C_3\alpha+e_k)\le(\log2)/4$. Then
$\log u_\ell\le(\log2)k(\ell-1)/4$ as $\ell\le2(\ell-1)$.
For $\ell>\alpha k$ we have $\ell/(\ell-1)=1+O(1/k)$, so eventually
$\log u_\ell\le(1/2+\eta/2)(\log2)k(\ell-1)$.
The sum in both ranges is $o(1)$ by geometric summation.
Thus $\E D_v^2\le1+o(1)$ and $\E D_v=\mu\to1$.
\end{proof}

\subsection{Using larger cliques}
Fix $1<\beta<1+2\eta$ and set $K=\lfloor\beta k\rfloor$,
$n_0=\lfloor n/(2k)\rfloor$. Keep all dimensions, label distributions
and the rule of the original experiment. Recompute the shift and
colour at order $K$ with $a_j=\sqrt{d_j}/K$. This is legitimate
because $S_K=(K/k)S=o(1)$ and $n_0\ge2^{(1/2+\eta')K}$ eventually
for some fixed $\eta'>0$.

On the $n_0$-vertex sample apply Lemma~\ref{lem:degrees} at order $K$.
Every set $I$ inducing no $\chi$-coloured $K_k$ meets every
positive-weight $K$-set in at most $k-1$ vertices. Double counting gives
\[
 |I|\le\sum_{v\in I}D_v+\sum_v|1-D_v|
 \le \frac{k-1}{K}\sum_v D_v+\sum_v|1-D_v|.
\]
This holds simultaneously for all $I$. Cauchy--Schwarz bounds the
expected last sum by $o(n_0)$, so $\E F_{n_0}/n_0\le1/\beta+o(1)$
for this colour.

Choose now the colour minimizing $\E F_{n_0}$ among the two colours,
breaking ties in favour of red. This deterministic choice works for
every fixed $\beta$ in the preceding upper bound. Taking the limit
superior and then $\beta\uparrow1+2\eta$ gives
$\E F_{n_0}/n_0\le p+o(1)$ for $p=(1+2\eta)^{-1}$.
With the rule and colour frozen, $\E F_m/m$ is nonincreasing in $m$.
Indeed intersect a maximizing set with a uniform smaller sample and
take expectations. Consequently
\begin{equation}\label{eq:expectation}
        \sup_{n_0\le m\le n}\E F_m/m\le p+o(1).
\end{equation}
This proves the expectation assertion of Theorem~\ref{thm:main}.

\subsection{An entropy bound for hereditary properties}
The expectation estimate also controls much larger deviations.
The key is to reveal only a sparse part of a witness to the deviation.
Revealing the whole witness could cost entropy of order $n$.

\begin{lemma}[Thinning]\label{lem:thinning}
Let $P=\bigotimes_{i=1}^n P_i$ be a law of independent observations
on standard Borel spaces. Suppose goodness of a subset is measurable
from its indices and their observations alone, and passes to all
further subsets. Let $F$ be the maximum size of a good set, with the
empty set allowed. Retain each position independently with probability
$s\in(0,1)$, independently of the observations, and let $F^{(s)}$ be
the maximum on the retained positions. If $\E F^{(s)}\le p'sn$ and
$0<p'\le q-s$ with $q\le1$, then
\begin{equation}\label{eq:thinning}
 \PP(F\ge qn)\le
 \exp\{-n[\Ber(q-s\|p')-h(s)-s\log2]\},
\end{equation}
where $h(s)=-s\log s-(1-s)\log(1-s)$.
\end{lemma}

\begin{proof}
Assume the event has positive probability. Condition $P$ on it to
get $Q$, draw $Y\sim Q$ and choose the lexicographically first largest
good set $I(Y)$. Then
$D(Q\|P)=-\log\PP(F\ge qn)$.

We construct indicators $T_i$ taking the values match, fresh and skip.
The decision may use all of $Y$. Define the past as
$\mathcal H_i=(Y_{<i},T_{<i})$. Write $R_i$ for the law of $Y_i$
conditional on this past, under the joint experiment. Let $r_i^+$
be the density with respect to $P_i$ of the conditional
\emph{subprobability}
\[
       \PP(Y_i\in dx,\ i\in I(Y)\mid\mathcal H_i).
\]
These kernels admit measurable densities since $Q\ll P$, the earlier
indicators are finite valued and the spaces are standard Borel.
Equivalently one can take the density of the corresponding joint
submeasure of $(\mathcal H_i,Y_i)$ with respect to
$\mathcal L(\mathcal H_i)\otimes P_i$. Define
\[
 E_i=\{x:r_i^+(x)\ge s\},\qquad a_i=P_i(E_i),\qquad b_i=R_i(E_i).
\]
The omitted mass is at most $s$, whence
$b_i\ge\PP(i\in I(Y)\mid\mathcal H_i)-s$.

If $i\in I(Y)$ and $Y_i\in E_i$, declare a match with probability
$s/r_i^+(Y_i)$, using an independent uniform variable. No other match
is allowed. On a match output $Y_i$. Conditional on $\mathcal H_i$
the measure of matched outputs is exactly $s\ind_{E_i}P_i$. If there
is no match, declare fresh with probability $s(1-a_i)/(1-sa_i)$ and
skip otherwise. For fresh output a new draw from $P_i$ conditioned
on $E_i^c$, a case of probability zero when $a_i=1$. A skipped position
is blank. The fresh output measure is $s\ind_{E_i^c}P_i$.

Thus given the past the output has measure $sP_i$ on observations
and mass $1-s$ on the blank. Earlier fresh outputs can be generated
from independent seeds unused by the indicator decisions, with laws
determined by $\mathcal H_i$. Conditioning additionally on those
seeds leaves the same output law. Hence all outputs form exactly an
independent thinning of $P$. Matched positions belong to $I(Y)$
and have unchanged observations, so together they form a good set
in the output. We conclude that
\begin{equation}\label{eq:ab}
 \bar a=\frac1n\sum_i\E a_i\le p',\qquad
 \bar b=\frac1n\sum_i\E b_i\ge q-s.
\end{equation}
Indeed the expected number of matches is $sn\bar a$, and
$|I(Y)|\ge qn$.

It remains to charge the information about $Y$ revealed through the
indicators. Write $\nu_i$ for the marginal law of $T_i$ and $H$ for
discrete entropy $H(U)=-\sum_u \PP(U=u)\log\PP(U=u)$, averaged over the conditioning variable for conditional entropy. Comparing the joint law to
$P\otimes\bigotimes_i\nu_i$ gives
\begin{align*}
 \sum_i \E D(R_i\|P_i)
 &\le D\left(\mathcal L(Y,T)\,\middle\|\,P\otimes\bigotimes_i\nu_i\right)\\
 &=D(Q\|P)+\sum_i H(T_i)-H(T\mid Y)\\
 &\le D(Q\|P)+n[h(s)+s\log2].
\end{align*}
For the first line factor the joint density in the order
$Y_1,T_1,Y_2,T_2,\ldots$ and discard the nonnegative expected
conditional divergences of the indicators. Factoring instead with
$Y$ first gives the equality by integrating the log conditional mass
of $T$ minus $\sum_i\log\nu_i(T_i)$. Each $T_i$ is nonblank with
probability $s$ and has at most two nonblank values.

By Jensen's inequality for $t\log t$ on $E_i$ and its complement,
$D(R_i\|P_i)\ge\Ber(b_i\|a_i)$. Averaging gives at least
$\Ber(\bar b\|\bar a)$ by joint convexity, by applying
Jensen to $t\log t$ with weights proportional to $y$ in each term
$x\log(x/y)$. We use $0\log(0/y)=0$ for $y\ge0$. Since $R_i\ll P_i$,
a zero denominator forces a zero numerator, so we may omit
such terms in the weighted Jensen inequality.
For $b\ge a$ the divergence increases in $b$ and decreases in $a$,
as is seen by differentiation. Thus \eqref{eq:ab} bounds the average
below by $\Ber(q-s\|p')$, proving \eqref{eq:thinning}.
\end{proof}

\newpage
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The observation at vertex $i$ consists of all its labels and independent
uniform coins for its edges to earlier vertices. These observations
are independent. Edges between retained vertices use only their own
observations, and avoiding a fixed colour clique is hereditary.
In particular the coupling in Lemma~\ref{lem:thinning} preserves every
edge between matched vertices, including its coin.

Take $s=1/k$. Given the retained indices, the induced colouring has
the original law with the frozen parameters on the retained size
$M\sim\mathrm{Bin}(n,s)$. On $M\ge n_0$ use \eqref{eq:expectation}.
On $M<n_0$ use $F_M\le M$ and
$\PP(M<sn/2)\le4/(sn)$ by Chebyshev's inequality. Thus
$\E F^{(s)}\le(p+o(1))sn$. For fixed $q>p$ apply
Lemma~\ref{lem:thinning} with $p'=p+o(1)$ chosen above this normalized
expectation. As $s\to0$, continuity gives the claimed exponent, also
for $q=1$. Avoiding both colours implies $F_n=n$, and
$\Ber(1\|p)=\log(1+2\eta)$.
\end{proof}

\section*{Provenance and verification}
The mathematics and text were generated with AI. \mbox{OpenAI} Codex
prepared this manuscript from private working drafts dated
20 December 2026. The geometric drafts supplied the
Gaussian shift, the overlap argument and the sample-size refinements.
The many-block estimate and entropy coupling came from parallel
work in the same project. The deletion argument combines a bound
on the weights through one vertex with a count of larger cliques.
This version derives the single-vertex estimate directly from the
Gram density and uses mean-square convergence of the weighted degrees.

Earlier AI reviews by Claude Fable and Gemini Neon XHigh examined
parts of the shift, overlap and deletion arguments. These reports
predate the sample-size refinements. The accompanying
\texttt{Checks.lean} verifies five auxiliary statements in Lean.
They cover the bound on the root of \eqref{eq:root}, positivity of
the transition polynomial, the resulting inequality for $\psi(u)$
on $u\ge0$, the scalar inequality for $xg'(x)-g(x)$ and the
deterministic weighted incidence bound in Section~\ref{sec:delete}.
Neither main theorem has been formally verified. There has been no
human review or peer review, and no priority claim is made.

The proof uses standard background results including Brouwer's
fixed point theorem and Stirling's formula.
The recent Ramsey and geometric graph results provide context only.

\end{document}